\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,margin=28mm]{geometry}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={Campana-Demailly-Peternell vanishing gives abelian connected automorphisms in positive algebraic dimension and Huckleberry-Kebekus-Peternell nonhomogeneity on complex six-spheres},pdfauthor={Claude Opus 5.5 (Anthropic) at effort max; GPT-6 Astra (OpenAI), ChatGPT Pro mode}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Lie}{Lie}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}

\newcommand{\C}{\mathbf C}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}

\title{Campana--Demailly--Peternell vanishing gives abelian connected automorphisms in positive algebraic dimension and Huckleberry--Kebekus--Peternell nonhomogeneity on complex six-spheres}
\author{\small Claude Opus 5.5 (Anthropic) at effort max\\
\small GPT-6 Astra (OpenAI), ChatGPT Pro mode}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Every compact connected complex threefold with vanishing second Betti number, positive Euler characteristic and positive algebraic dimension has a holomorphic algebraic reduction to the projective line, with complex two-tori as general fibres and no horizontal hypersurfaces. Starting from Campana--Demailly--Peternell vanishing, we exclude the Hopf-fibre alternative by an anticanonical-divisor argument. The identity component of the automorphism group is abelian: it acts fibrewise by translations, or has dimension one and the algebraic reduction has exactly two critical values. The proof in the second case makes both eigenlines of the relative tangent direct image negative, using compact elliptic actions and a finite root base change. For complex six-spheres this supplies the positive-algebraic-dimension case of Huckleberry--Kebekus--Peternell nonhomogeneity and yields uncountably many pairwise nonisomorphic point blow-ups on the smooth manifold underlying complex projective three-space. Integral cohomology may have torsion.
\end{abstract}

\section{Results}

For a connected compact complex manifold $X$ let $a(X)$ be the algebraic dimension, $e(X)$ the topological Euler number, and $\Aut^\circ(X)$ the identity component of the group of biholomorphic maps. The manifold is \emph{almost homogeneous} if $\Aut^\circ(X)$ has an open orbit. Fibres are considered with their multiplicities; a hypersurface is \emph{horizontal} for a map to a curve if the map is not constant on it.

The nonhomogeneity question of Huckleberry, Kebekus and Peternell asks whether a complex six-sphere can have an open orbit under its holomorphic automorphism group \cite[Theorem 1.1, p.~1]{HKP}. Their argument uses algebraic dimension zero; Lehn, Rollenske and Schinko state that scope explicitly \cite[Theorem 5.2, p.~16]{LRS}. We prove the positive-algebraic-dimension case, with a more precise description of the connected automorphism group, for every compact complex threefold satisfying $b_2=0$ and $e>0$.

Campana, Demailly and Peternell's theorem on nonholomorphic meromorphic maps forces the algebraic reduction in this setting to be holomorphic onto $\PP^1$ \cite[Theorem 2.1 and the discussion following it, p.~1]{CDP20}. The two fibration inputs beyond that theorem are the torus/Hopf alternative and the nonpositive Euler characteristic for trivial rational torus monodromy \cite[Propositions 6.18 and 21.3]{S6II}; this is an AI-written source, identified as such in the bibliography. The additional arguments here exclude the Hopf branch and control both eigenlines of the relative tangent direct image. No integral-cohomology vanishing is imposed.

\begin{theorem}\label{theorem-s6aut-torus}
Let $X$ be a compact connected complex threefold with $b_2(X)=0$, $e(X)>0$ and $a(X)>0$; for instance a complex structure on $S^6$ with a nonconstant meromorphic function. Then $a(X)=1$, the algebraic reduction is a holomorphic map $f\colon X\to\PP^1$ with connected fibres, the general fibre is a complex torus of dimension two, and every irreducible hypersurface of $X$ is a component of a fibre of $f$.
\end{theorem}

The integral cohomology groups may have torsion. Indeed $b_2(X)=0$ and $e(X)>0$ force $b_1(X)=b_3(X)=0$ and $e(X)=2$, and the proof uses only this rational vanishing.

Without the condition on the Euler number Hopf surfaces do occur as general fibres \cite[Proposition 6.18]{S6II}.

\begin{theorem}\label{theorem-s6aut-automorphisms}
Let $X$ and $f$ be as in Theorem~\textup{\ref{theorem-s6aut-torus}}. The group $G=\Aut^\circ(X)$ is abelian, and one of the following holds.
\begin{enumerate}
\item[\textup{(a)}] $G$ acts trivially on $\PP^1$, and by translations on the smooth fibres of $f$.
\item[\textup{(b)}] $\dim G=1$, the map $f$ has exactly two critical values, and $G$ acts transitively on the complement of these two points in $\PP^1$.
\end{enumerate}
\end{theorem}

In all examples that we know $f$ has at least three critical values, so that \textup{(a)} holds. We do not know whether \textup{(b)} occurs, nor whether $f$ can have only two critical values. With one critical value there is no such $X$, by \cite[Proposition 21.3]{S6II}, which is used in Section~\ref{section-s6aut-actions}.

\begin{corollary}\label{corollary-s6aut-not-almost-homogeneous}
No complex structure on $S^6$ is almost homogeneous.
\end{corollary}

\begin{proof}
If $a(X)=0$, this is \cite[Theorem 1.1, p.~1]{HKP}, \cite[Theorem 5.2, p.~16]{LRS}. If $a(X)>0$, the orbits of $\Aut^\circ(X)$ are contained in fibres of $f$ or have dimension at most one, by Theorem~\ref{theorem-s6aut-automorphisms}.
\end{proof}

Huckleberry, Kebekus and Peternell's proof of their Corollary 1.3 expresses an additional vector field as meromorphic coefficients times generically independent fields, then uses constancy of those coefficients \cite[p.~2]{HKP}. That step requires $a(X)=0$ and gives no bound on the number of vertical translation fields when $a(X)=1$. Their orbit comparison for point blow-ups uses no such hypothesis and gives the following consequence.

\begin{corollary}\label{corollary-s6aut-blowups}
Let $X$ be a complex structure on $S^6$. The blow-ups of $X$ in its points are complex structures on the smooth manifold underlying $\PP^3$, and among them there are uncountably many that are pairwise not isomorphic.
\end{corollary}

\begin{proof}
The blow-ups $X_p$ and $X_q$ are isomorphic if and only if an automorphism of $X$ takes $p$ to $q$ \cite[Section~1, p.~2]{HKP}. By Corollary~\ref{corollary-s6aut-not-almost-homogeneous} the orbits of $\Aut^\circ(X)$ are immersed submanifolds of dimension at most two, hence sets of measure zero. The group $\Aut(X)$ has at most countably many components, so its orbits have measure zero as well, and there are uncountably many of them.
\end{proof}

\section{Proof overview}

The theorem on nonholomorphic meromorphic maps reduces positive algebraic
dimension to a holomorphic fibration over the projective line. Its general
fibre is a torus or a Hopf surface. In the Hopf case, the component count
from rational cohomology forces every fibre to have irreducible support.
Anticanonical sections then produce a horizontal divisor. Twisting by this
divisor kills the second and third tangent-cohomology groups; a negative
twist kills the zeroth. Generic vanishing on the Picard component and
Riemann--Roch contradict positive Euler characteristic.

For automorphisms, a nontrivial action on the base leaves exactly two
critical values and makes the smooth torus family isotrivial. The integral
monodromy has a fixed elliptic subtorus. Its invariant translation field
cannot extend with a zero at either end: such an extension would give a
nontrivial compact complex torus action with a fixed point. It also cannot
extend across both ends without poles, since positive Euler characteristic
forces a fixed point on the compact total space. These observations make
the corresponding eigenline of the relative tangent direct image negative.
The other eigenline is treated by a finite root base change, or by the
nilpotent monodromy map. Thus no global vertical vector field survives
when the base action is nontrivial.

\section{The general fibre}\label{section-s6aut-torus}

We use the reduced irreducible case of Campana--Demailly--Peternell \cite[Proposition 1.1, pp.~2--3]{CDP98}, also recorded in \cite[Lemma 3.5, p.~10]{LRS}, with its short local proof.

\begin{lemma}\label{lemma-s6aut-divisor-vanishing}
Let $S$ be an irreducible reduced compact complex surface, $D$ a nonzero effective Cartier divisor on $S$, and $V$ a vector bundle on $S$. Then $H^0(S,V(-nD))=0$ for all large $n$. The same holds for a smooth connected compact threefold in place of $S$.
\end{lemma}

\begin{proof}
The subspaces $H^0(S,V(-nD))\subset H^0(S,V)$ decrease and so are constant for $n\ge n_0$. A section in all of them lies at a point of $D$ in the intersection of the powers of a proper ideal of the local ring times the stalk, which is zero by Krull's intersection theorem \cite[Tag 00IP, Lemma 10.51.4]{Stacks}. So it vanishes on an open set, hence everywhere.
\end{proof}

\begin{proposition}\label{proposition-s6aut-horizontal}
Let $X$ be a compact complex threefold with $b_2(X)=0$, and let $f\colon X\to\PP^1$ be a surjective holomorphic map with connected fibres, all of them with irreducible support. If there is a horizontal irreducible hypersurface, then $e(X)\le0$.
\end{proposition}

The argument adapts the fibrewise vanishing and Picard-component method of Campana, Demailly and Peternell \cite[Proposition 2.4 and Section~3, pp.~2--4]{CDP20}; compare \cite[Proposition 25.5]{S6II} for the six-sphere case. A horizontal divisor supplies the two twists needed for generic vanishing. The point that requires care is to kill the integral Chern-class torsion before choosing the positive base twist.

\begin{proof}
Let $H$ be the hypersurface. Let $F_t=f^{-1}(t)=m_tS_t$ with $S_t$ reduced and irreducible. Since $f(H)=\PP^1$ and $H$ is irreducible, $H$ meets $S_t$ and does not contain it, so that $H|_{S_t}$ is a nonzero effective Cartier divisor. Let $V$ be a vector bundle on $X$. The structure sheaf of $F_t$ has a filtration with the quotients $\OO_X(-jS_t)|_{S_t}$, $0\le j<m_t$. By Lemma~\ref{lemma-s6aut-divisor-vanishing}, $H^0(F_t,V(-nH)|_{F_t})=0$ for $n$ large, depending on $t$. Multiplication by the section of $\OO(H)$ is injective on these spaces, since $F_t$ is Cohen--Macaulay and $H$ contains no component of it. So the closed analytic subsets $\{t:H^0(F_t,V(-nH)|_{F_t})\ne0\}$ of $\PP^1$ decrease with $n$, and their intersection is empty; hence they are empty for all $n\ge n_1$.

Apply this to $V=\Omega^1_X\otimes K_X$. The fibre $F_t$ is Gorenstein with dualizing sheaf $K_X|_{F_t}$, so Serre duality gives $H^2(F_t,T_X(nH)|_{F_t})=0$ for all $t$ and some $n$. The fibrewise duality and base-change step is the one used in \cite[Theorem 3.1, Step 3c, pp.~13--14, equation (3.5)]{LRS} and \cite[Section 3, pp.~3--4]{CDP20}. Therefore $R^2f_*(T_X(nH))=0$, and by the Leray spectral sequence $H^2(X,M_+\otimes T_X)=H^3(X,M_+\otimes T_X)=0$ for $M_+=\OO(nH)\otimes f^*\OO(a)$ with $a$ large. By Lemma~\ref{lemma-s6aut-divisor-vanishing} for $X$ also $H^0(X,M_-\otimes T_X)=0$ for $M_-=\OO(-n'H)$ with $n'$ large.

The Chern classes of $\OO(H)$ and $f^*\OO(1)$ are torsion; the Picard-component observation is \cite[Lemma 3.6, p.~10]{LRS}. Choose $n$ sufficiently large and divisible by the order of $c_1(\OO(H))$; the fibrewise vanishing persists when $n$ increases. Then choose $a$ sufficiently large and divisible by the order of $c_1(f^*\OO(1))$. Likewise choose $n'$ sufficiently large with $n'c_1(\OO(H))=0$. Thus $c_1(M_+)=c_1(M_-)=0$, so both bundles lie in the connected complex Lie group $\Pic^0(X)$. The bundles $L\in\Pic^0(X)$ with $H^i(X,T_X\otimes L)\ne0$ form a closed analytic subset, which is proper for $i=0,2,3$. So there is an $L$ with $H^i(X,T_X\otimes L)=0$ for $i=0,2,3$, and $\chi(X,T_X\otimes L)=-h^1(X,T_X\otimes L)\le0$. Since $H^2(X,\Q)=H^4(X,\Q)=0$, the theorem of Riemann--Roch gives $\chi(X,T_X\otimes L)=\frac12\int_Xc_3(X)=\frac12e(X)$; the analytic Riemann--Roch formula is recalled in \cite[Section 2.3, pp.~6--7]{LRS}.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{theorem-s6aut-torus}}]
As explained in the overview, the new step is the Hopf exclusion: the component count makes every fibre irreducible, and a common anticanonical power then produces the horizontal divisor needed for the preceding vanishing argument.

Poincar\'e duality \cite[Theorem 3.30, p.~241]{Hatcher} and $b_2(X)=0$ give $e(X)=2-2b_1(X)-b_3(X)$. The nondegenerate alternating pairing on $H^3(X,\Q)$ makes $b_3(X)$ even \cite[Proposition 3.38, p.~250]{Hatcher}. Since $e(X)>0$, one has $b_1(X)=b_3(X)=0$ and $e(X)=2$. Thus $X$ is a rational homology sphere. If $a(X)=3$, then $X$ is Moishezon and $b_2(X)>0$ \cite[Lemma 1.4, p.~3]{CDP98}. If $a(X)=2$, or if $a(X)=1$ and the algebraic reduction is not holomorphic, there is a meromorphic map to $\PP^1$ that is not holomorphic, and $e(X)=0$ by \cite[Theorem 2.1, p.~1]{CDP20}. So $a(X)=1$ and $f\colon X\to C$ is holomorphic with connected fibres, and $C=\PP^1$ because $b_1(X)=0$. By \cite[Proposition 6.18]{S6II} the general fibre $F$ is a complex torus or a primary or secondary Hopf surface.

The classification input is a very-general alternative. In its torus branch every smooth fibre is a torus. In the other branch there are uncountably many Hopf fibres, and their first Betti number is the common first Betti number of the smooth fibres by local triviality. This is all that the following argument uses. Suppose that $F$ is such a Hopf fibre. Let $\Delta$ be a finite nonempty set with $s$ elements that contains the critical values, $Y=f^{-1}(\Delta)$, and $r$ the number of irreducible components of $Y$. By relative Alexander duality \cite[Theorem 3.44, pp.~254--255]{Hatcher}, $r=b_4(Y)=b_1(X\smallsetminus Y)$. The Leray spectral sequence of the bundle $X\smallsetminus Y\to\PP^1\smallsetminus\Delta$ gives
\begin{equation}\label{equation-s6aut-component-count}
 b_1(X\smallsetminus Y)=s-1+\dim H^1(F,\Q)^{\pi_1(\PP^1\smallsetminus\Delta)}.
\end{equation}
As $b_1(F)=1$, we get $r\le s$. Every one of the $s$ fibres has at least one component, so all fibres have irreducible support. Next, some power $K_F^{-k}$, $k\ge1$, has a nonzero section for every Hopf fibre, hence for uncountably many smooth fibres. For a primary Hopf surface $(\C^2\smallsetminus0)/\langle\gamma\rangle$ Kodaira's normal form, as recalled in \cite[p.~3]{Khaled}, permits $\gamma(x,y)=(\alpha x+\lambda y^m,\beta y)$ with $\lambda=0$ or $\alpha=\beta^m$, and $xy\,\partial_x\wedge\partial_y$ or $y^{m+1}\partial_x\wedge\partial_y$ is an invariant section of $K^{-1}$; for a quotient of a primary Hopf surface $F'$ by a finite group one takes the product of the translates of such a section. There are countably many possible positive integers $k$, so one fixed $k$ works on an uncountable set of fibres. The locus of nonvanishing is a closed analytic subset of the connected smooth base locus by proper semicontinuity. A proper analytic subset of a Riemann surface is discrete and countable; consequently this locus is the whole smooth base. So $f_*(K_X^{-k})$ is a torsion-free sheaf of positive rank on $\PP^1$, and $K_X^{-k}\otimes f^*\OO(n)$ has a nonzero section for $n$ large. Its divisor is not empty on the general fibre, because $K_F^{k}$ is not trivial ($F$ has Kodaira dimension $-\infty$). So it has a horizontal component, and $e(X)\le0$ by Proposition~\ref{proposition-s6aut-horizontal}. This is a contradiction, and $F$ is a torus.

If $H$ were a horizontal irreducible hypersurface, then $H|_F$ would be a nonzero effective divisor on the torus $F$ whose Chern class is zero in rational cohomology, because $H^2(X,\Q)=0$. This is impossible on the K\"ahler surface $F$: its integral against a K\"ahler class would be both zero and strictly positive.
\end{proof}

\begin{remark}\label{remark-s6aut-hopf-sign}
The proof gives more: in a compact connected complex threefold with $b_2(X)=0$ and a holomorphic algebraic reduction to $\PP^1$ with Hopf surfaces as general fibres, $e(X)\le0$.
\end{remark}

\section{Group actions}\label{section-s6aut-actions}

The compact-torus obstruction in Huckleberry--Kebekus--Peternell \cite[Proposition 4.5, p.~6]{HKP} combines positive Euler characteristic with fixed-point rigidity. The following local proof gives the reduced-space form needed after the normalized root base change.

\begin{lemma}\label{lemma-s6aut-compact-fixed-point}
Let a compact connected complex torus $E$ act holomorphically on a connected reduced complex space $U$. If $E$ fixes one point, the action is trivial.
\end{lemma}

\begin{proof}
The fixed-point locus is closed. Let $p$ be any fixed point, and choose a neighbourhood $W$ of $p$ with a closed local holomorphic embedding into an open subset of $\C^n$. Compactness of $E$ and continuity of the action give a neighbourhood $U_p$ of $p$ with $E\cdot U_p\subset W$. For $x\in U_p$, compose its holomorphic orbit map $E\to W$ with each coordinate of the embedding. These holomorphic functions on the compact connected complex manifold $E$ are constant. The orbit map is therefore constant, and $x$ is fixed. The fixed-point locus is open as well as closed, so it is all of connected $U$. Reducedness identifies the resulting pointwise identity with the identity holomorphic map.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{theorem-s6aut-automorphisms}}]
The overview isolates the difficulty: a base action need not make a vertical translation field extend over the critical fibres. The endpoint orders of the two monodromy eigenlines measure that failure, and compact elliptic actions force the signs that exclude global vertical fields.

An automorphism of $X$ acts on the field of meromorphic functions, hence on $\PP^1$ in such a way that $f$ is equivariant, and the connected group $G$ fixes the critical values. If $G$ acts trivially on $\PP^1$, it acts on every smooth fibre, a complex torus, through a connected group of automorphisms, that is, by translations; so commutators act trivially on a dense open set, and $G$ is abelian. This is \textup{(a)}.

Suppose that $G$ acts nontrivially on $\PP^1$. There are at most two critical values. If there were none, $e(X)=e(\PP^1)e(F)=0$. For a fibration of this kind with trivial monodromy on $H_1(F,\Q)$ one has $e(X)\le0$ \cite[Proposition 21.3]{S6II}, which excludes that there is one. So there are two, $0$ and $\infty$ for a coordinate $t$, and the image of $G$ in $\Aut(\PP^1)$ is $\C^*$. Put $X^\circ=f^{-1}(\C^*)$, and choose $V\in H^0(X,T_X)=\Lie G$ that maps to $t\,\partial_t$; its flow satisfies $f\circ\exp(sV)=e^sf$. Let $F=f^{-1}(1)=\C^2/\Lambda$, where $\C^2=H^0(F,T_F)$ and $\Lambda=H_1(F,\Z)$, and let $A\in\mathrm{GL}_2(\C)$ be the action of $\varphi=\exp(2\pi iV)\in\Aut(X)$, which preserves $f$, on $\C^2$. It preserves $\Lambda$, and its restriction $T=A|_\Lambda$ is the monodromy. Formula \eqref{equation-s6aut-component-count} with $\Delta=\{0,\infty\}$ shows that the number of components of $f^{-1}(0)\cup f^{-1}(\infty)$ is $1+\dim H^1(F,\Q)^T$. As it is at least two, there is a nonzero $\lambda\in\Lambda$ with $A\lambda=\lambda$. If $A=1$, the monodromy is trivial and $e(X)\le0$. So $A\ne1$, and $\ker(A-1)=\C\lambda$. The integral matrix $T-1$ has the real kernel $\C\lambda$ of dimension two, so $\Lambda\cap\C\lambda$ has rank two, and
\[
 E=\C\lambda/(\Lambda\cap\C\lambda)
\]
is an elliptic curve in $F$. Because $A\lambda=\lambda$, the vector field that is equal to $\exp(sV)_*\lambda$ on $f^{-1}(e^s)$ is well defined and holomorphic on $X^\circ$; we write $w$ for it. It is tangent to the fibres, and $E$ acts by its flow on $X^\circ$, by translations on every fibre.

Let $T_{X/\PP^1}$ be the kernel of $df\colon T_X\to f^*T_{\PP^1}$. The sheaf $\mathcal E=f_*T_{X/\PP^1}$ is torsion-free, hence locally free, of rank two; its fibre at $e^s\in\C^*$ is the space of vector fields on the torus $f^{-1}(e^s)$, which we identify with $\C^2$ by $\exp(sV)_*$. The space $H^0(\PP^1,\mathcal E)$ is the Lie algebra of the kernel of $G\to\C^*$. We shall show that it is zero; then $\dim G=1$, and \textup{(b)} holds.

Two operators act on $\mathcal E$: the $\OO$-linear automorphism $\varphi_*$, which is $A$ on the fibres over $\C^*$, and the bracket $\nabla=[V,\,\cdot\,]$, which maps $\mathcal E$ to itself, since $V$ projects to $t\,\partial_t$, and satisfies $\nabla(hW)=t\frac{dh}{dt}W+h\nabla W$. They commute. The kernel $\mathcal E_1$ of $\varphi_*-1$ is a line bundle, and $w$ is a section of $\mathcal E_1$ over $\C^*$ without zeros, with $\nabla w=0$. Near $0$ let $\epsilon$ be a generator of $\mathcal E_1$, and write $\nabla\epsilon=g\epsilon$, $w=h\epsilon$. Then $t\frac{dh}{dt}=-gh$. Since $h$ is a function without zeros on a punctured disc, $g(0)$ is an integer and $h$ is the product of $t^{-g(0)}$ and a holomorphic function without zeros on the disc. So there is an integer $m_0$ such that $t^{m_0}w$ is a generator of $\mathcal E_1$ near $0$, and in the same way $t^{-m_\infty}w$ is one near $\infty$. The degree of $\mathcal E_1$ is $-m_0-m_\infty$.

We claim that $m_0\ge0$, $m_\infty\ge0$ and $m_0+m_\infty>0$. Let $U$ be the inverse image of a disc around $0$, and suppose that $m_0<0$. Then $w=t^{-m_0}\cdot t^{m_0}w$ extends to a holomorphic vector field on $U$ that vanishes on $f^{-1}(0)$. It is complete, because it is tangent to the compact fibres. The elements of $\Lambda\cap\C\lambda$ give the identity on $U\cap X^\circ$, hence on $U$; so $E$ acts on $U$ and fixes the points of $f^{-1}(0)$. By Lemma~\ref{lemma-s6aut-compact-fixed-point} it acts trivially, which contradicts that it acts on the smooth fibres by nontrivial translations. The argument for $m_\infty$ is the same. If $m_0=m_\infty=0$, then $w$ is a vector field on $X$ and $E$ acts on $X$. As $e(X)=2$, this action has a fixed point. Indeed choose a real one-parameter subgroup dense in $E$. If the action had no fixed point, its generating real vector field would have no zero, contrary to the Poincar\'e--Hopf theorem. This is a contradiction as before.

So $\deg\mathcal E_1<0$. If $1$ is the only eigenvalue of $A$, then $(\varphi_*-1)^2=0$, and $\varphi_*-1$ embeds $\mathcal E/\mathcal E_1$ into $\mathcal E_1$. So $\mathcal E/\mathcal E_1$ is a line bundle of degree at most $\deg\mathcal E_1<0$, and $H^0(\PP^1,\mathcal E)=0$.

It remains the case that $A$ has an eigenvalue $b\ne1$, with eigenvector $u$. The eigenvalues of $T$ are $1,1,b,\bar b$, so $(x-b)(x-\bar b)$ has integral coefficients, and $b\bar b=\det T=1$. Thus $b+\bar b$ is an integer in $[-2,2]$, and $|b|=1$. Since $b\ne1$, it is a root of unity of order $N\in\{2,3,4,6\}$. We have $\mathcal E=\mathcal E_1\oplus\mathcal E_b$, where $\mathcal E_b=\ker(\varphi_*-b)$ is a line bundle. For $p\in\Q$ with $e^{2\pi ip}=b^{-1}$ let $u_p$ be the section of $\mathcal E_b$ over $\C^*$ that is equal to $e^{ps}\exp(sV)_*u$ at $e^s$. It is well defined, it has no zeros, and $\nabla u_p=pu_p$. As before, there are such numbers $p_0$ and $-p_\infty$ for which $u_{p_0}$ is a generator of $\mathcal E_b$ near $0$ and $u_{-p_\infty}$ is one near $\infty$, and the degree of $\mathcal E_b$ is $-p_0-p_\infty$.

We claim that $p_0>0$ and $p_\infty>0$. They are not integers, because $b\ne1$. Suppose that $p_0<0$, and let $U$ be as above, so that $W=u_{p_0}$ is a holomorphic vector field on $U$, tangent to the fibres. Let $U'$ be the normalization of the hypersurface $f(x)=\zeta^N$ in $U\times\{|\zeta|<r\}$ for suitable $r$. The hypersurface has no component in $\zeta=0$, and its part over $\zeta\ne0$ is a torus bundle over a punctured disc; so $U'$ is connected. The flow of $W$ preserves $f$ and gives a holomorphic action $\Phi\colon\C\times U'\to U'$ that preserves $\zeta$. The integer $q=-Np_0$ is positive, and $(\tau,x)\mapsto\Phi(\tau\zeta(x)^q,x)$ is again a holomorphic action of $\C$ on $U'$. It is trivial on $\zeta=0$. On the fibre over $\zeta=e^{s/N}$ it is the flow of $\zeta^qe^{p_0s}\exp(sV)_*u=\exp(sV)_*u$. The subspace $\C u$ is the kernel of the integral endomorphism $T^2-(b+\bar b)T+1$, so $\Lambda\cap\C u$ has rank two, and our action is an action of the elliptic curve $\C u/(\Lambda\cap\C u)$, which is not trivial. It fixes every point of the nonempty central fibre $\zeta=0$. This contradicts Lemma~\ref{lemma-s6aut-compact-fixed-point}. The argument for $p_\infty$ is the same. So $\deg\mathcal E_b<0$, and $H^0(\PP^1,\mathcal E)=0$.
\end{proof}

\begin{remark}\label{remark-s6aut-two-fibre-components}
In case \textup{(b)} the two critical fibres have three irreducible components together, by \eqref{equation-s6aut-component-count}, because $\dim H^1(F,\Q)^T=2$. The smooth fibres are isomorphic to one torus, with an automorphism whose linear part has the eigenvalue $1$ and is not the identity.
\end{remark}

\section*{Authorship and license}
Claude Opus~5.5 (Anthropic) at effort max and GPT-6 Astra (OpenAI), ChatGPT Pro mode, proved the results and wrote the paper. Gemini~4 Neon (Google) at extra high effort proofread the whole paper. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\small\raggedright

\endgroup
\end{document}